\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,geometry,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\Q}{\mathbf Q}
\newcommand{\C}{\mathbf C}
\newcommand{\Tr}{\operatorname{Tr}}
\title{Rational \(L\)-functions at infinite-order weights in \(\Z_p\)-towers of curves}
\author{requirebuzz}
\date{First edition}
\begin{document}
\maketitle
\begin{abstract}
We answer Question 6.2 of Daqing Wan's \emph{Zeta Functions of \(\Z_p\)-Towers of Curves}. For every prime \(p\), a geometric \(\Z_p\)-tower of the projective line over \(\F_p\), ramified only at infinity, has a non-classical weight at which its \(L\)-function is rational. More precisely, at each fixed weight \(0\ne t\in p\Z_p\) (in \(4\Z_2\) if \(p=2\)), we determine exactly which \(L\)-series occur among the one-point Artin--Schreier--Witt towers considered here. We also show that in any geometric finitely ramified tower, the weights in the open unit disk giving algebraic \(L\)-functions are algebraic over \(\Q_p\) and form a countable, Galois-stable set.
\end{abstract}

\section{The statement and the tower}
Let \(\Lambda=\Z_p[[T]]\), with maximal ideal \(\mathfrak m=(p,T)\). For \(t\in\C_p\) with \(|t|<1\), the universal character \(a\mapsto(1+T)^a\) on \(\Z_p\) specializes to \(a\mapsto(1+t)^a\). Call \(t\) classical if \(1+t\) is a \(p\)-power root of unity. For polynomials \(h_j\in\F_p[X]\), put
\[
 f=\sum_{j\ge0}p^j[h_j(X)],\qquad Fy-y=f ,
\]
where \([\,]\) is Teichm\"uller lift and \(F\) is Witt Frobenius. The first layer is totally ramified at infinity if \(h_0\) is nonconstant after Artin--Schreier reduction. Both the full image and the inertia image are then closed subgroups of \(\Z_p\) surjecting modulo \(p\); they equal \(\Z_p\). Thus the tower has no constant-field extension and is unramified away from infinity. For a closed point \(x\) of degree \(d\) on \(\mathbf A^1_{\F_p}\), the image of arithmetic Frobenius is
\[
 a_x=\Tr_d(f(x))=\sum_{\ell=0}^{d-1}F^\ell f(x)\in\Z_p,
\]
by telescoping \(F^dy-y\); use this sign for the identification of the Galois group. Write
\[
 L_f(T,s)=\prod_x(1-(1+T)^{a_x}s^{\deg x})^{-1}
         =\sum_{m\ge0}a_m(T)s^m .
\]
An individual \(a_m\) here has integer index \(m\), as opposed to the Frobenius image \(a_x\). The same expression applies to intermediate choices of \(f\) that do not yet define a surjective tower.

\begin{theorem}\label{single}
For any fixed \(0\ne t\in p\Z_p\), restricted to \(t\in4\Z_2\) when \(p=2\), the specialized \(L\)-series attained by these one-point towers are exactly
\[
 (1-ps)^{-1}+ts\Z_p\langle s\rangle,
\]
where \(\Z_p\langle s\rangle\) is the ring of power series whose coefficients tend to zero \(p\)-adically.
\end{theorem}
In particular, \(t=p\) and \(L=1\) work for odd \(p\); \(t=4\) and \(L=(1-2s)^{-1}\) work for \(p=2\). These \(1+t\) are not roots of unity. This answers \href{https://arxiv.org/html/1912.01571#S6}{Wan, Question 6.2}, not his Questions 7.3 or 7.4 on wider meromorphic continuation.

\section{Restricted coefficients and interpolation}
\begin{lemma}\label{restricted}
For every \(f\) above, \(a_m(T)\) tends to zero in the \(\mathfrak m\)-adic topology, and \(L_f(0,s)=(1-ps)^{-1}\).
\end{lemma}
\begin{proof}
The second statement counts monic polynomials over \(\F_p\) by degree. Put \(\delta_k=(1+T)^{p^k}-1\), which belongs to \(\mathfrak m^{k+1}\) by successive \(p\)-th powers. Modulo \(\mathfrak m^b\) only finitely many Witt coordinates are relevant. Reinterpret the Euler coefficient as a sum indexed by monic polynomials of degree \(m\): its weight is determined by the Witt sum of \(f\) over the roots with multiplicity. For a fixed coordinate of the truncated sum, the Witt addition polynomials are weighted-homogeneous, with weight \(p^j\) on the \(j\)-th input coordinate. Substitution of the finitely many \(h_j\) therefore gives a symmetric polynomial in the roots of total degree bounded in terms of \(b,f\), independently of the number of roots. Equivalently, for a fixed \(b\) all the relevant sum coordinates depend only on the first \(D_b\) coefficients of the monic polynomial for a fixed \(D_b\). At degree \(m\ge D_b+b\), each choice of these coefficients occurs \(p^{m-D_b}\) times, so the weighted sum vanishes modulo \(\mathfrak m^b\).
\end{proof}

For \(h\in\F_p[X]\), set \(B_{f,k}(h)=(L_{f+p^k[h]}-L_f)/\delta_k\). This belongs to \(s\Lambda[[s]]\): in each factor, the added part of the weight has the form \((1+\delta_k)^{\Tr_d[h(x)]}\). The first-order expansion gives, on reducing modulo \((p,T)\),
\[
 B_{f,k}(h)=\sum_{m\ge1}D_m(h)s^m,\qquad
 D_m(h)=\sum_{x\in\F_{p^m}}h(x).
 \tag{1}
\]
Indeed the derivative of the Euler product after dividing by \(\delta_k\) is \(L_f\) times the sum over closed points, where a degree-\(d\) point contributes its residue trace reduced modulo \(p\) in each degree \(m\) divisible by \(d\). There is no extra multiplicity \(m/d\), because the derivative of \(1/(1-z)\) divided by that factor produces \(z/(1-z)\). Its \(d\) conjugates in \(\F_{p^m}\) account for the same residue trace. Finally \(L_f\equiv1\bmod\mathfrak m\) from Lemma~\ref{restricted}. The finite field power sum gives
\[
 D_m(X^{p^d-1})=-\mathbf1_{m\mid d}. \tag{2}
\]
Thus every finite-support sequence is realized by eliminating the prescribed entries in descending order using these monomials. If \(p\) is odd, \(D_m(X)=0\) for all \(m\); if \(p=2\), \(D_m(X+X^5)=0\) for every \(m\). The latter follows since the only positive \(m\) with \(2^m-1\mid5\) is \(m=1\). The reduced polynomials \(X\) and \(X+X^5\) are nonconstant, so one can force a nonconstant reduction at the initial step by adding a suitable scalar multiple of the applicable kernel polynomial.

\begin{proof}[Proof of Theorem~\ref{single}]
The necessary inclusion follows from Lemma~\ref{restricted}, after specializing \(T=t\): subtract the value at zero and divide by the fixed nonzero \(t\). For sufficiency, begin with \(f=0\) before digit zero. For each \(k\ge0\), \(v_p(\delta_k(t))=v_p(t)+k\); this is the usual binomial valuation on \(1+p\Z_p\) for odd \(p\) and on \(1+4\Z_2\) for \(p=2\). Suppose the discrepancy from the target is in \(\delta_k(t)s\Z_p\langle s\rangle\), as holds initially. Divide by \(\delta_k(t)\) and reduce modulo \(p\). The result is finite-support. Use (1)--(2) to pick \(h_k\) giving this discrepancy, with nonconstant reduced \(h_0\) as above. Because \(t\in p\Z_p\) and higher variations after division by \(\delta_k(t)\) vanish modulo \(p\), the new discrepancy is divisible by \(p\delta_k(t)\), or equivalently \(\delta_{k+1}(t)\). The limit of the partial Witt sums defines the desired tower, and agreement follows coefficientwise at all precision.
\end{proof}

\section{A necessary condition for all geometric towers}
\begin{theorem}
For a geometric, finitely ramified \(\Z_p\)-tower of smooth projective curves over a finite field, the set of \(t\) in the open unit disk for which \(L(T,s)|_{T=t}\) is algebraic over \(\C_p(s)\) is at most countable, consists of points algebraic over \(\Q_p\), and is Galois-stable. The same conclusions hold for the rationality set.
\end{theorem}
\begin{proof}
Take the Euler product on the fixed complement of the tower's ramification locus. There is a prime of infinite inertia: otherwise all inertia is trivial because \(\Z_p\) has no nontrivial finite subgroup, and the degree-zero class group would forbid an infinite geometric unramified abelian extension. For primitive finite characters the Swan conductor at such a prime tends to infinity, since every bounded-conductor inertia quotient is finite. Such specializations are polynomials of unbounded degree by the trace formula and the Grothendieck--Ogg--Shafarevich formula. Here the character is geometrically nontrivial, so \(H^0_c,H^2_c\) vanish; the degree is \(2g-2+\sum_{x\notin U}(1+\operatorname{Sw}_x)\deg x\).

For degree bounds \(b,c\), form the coefficient matrix with columns \(s^uL^v\) for \(0\le u\le b\), \(0\le v\le c\). At a finite weight whose polynomial has degree \(>b\), the leading degrees of these columns are distinct. Thus a maximal minor over \(\Z_p[[T]]\) is nonzero. Every weight admitting a relation of these bounded degrees is a zero of this minor. By Weierstrass preparation there are only finitely many such zeros in the open unit disk and each is algebraic over \(\Q_p\). Taking the union over the bounds proves countability, while the full system of minors is Galois-invariant. The rationality sublocus is separately invariant by Galois equivariance of the coefficients.
\end{proof}

\section*{Scope and sources}
This manuscript gives the full single-weight interpolation theorem and the necessary condition for algebraic weights. Simultaneous prescription at multiple non-classical weights, derivative interpolation, common ramification breaks, and the construction of a perfect set of overconvergent weights are separate results and are not asserted by this paper. The construction uses the standard Artin--Schreier--Witt correspondence, for which see \href{https://webapps.math.uci.edu/~dwan/genus.pdf}{Kosters--Wan, \emph{Genus growth in \(\Z_p\)-towers of function fields}, Theorem 2.2, Proposition 3.3 and Remark 4.11}. Compare \href{https://arxiv.org/abs/1206.5513}{Davis--Wan, \emph{\(L\)-functions of \(p\)-adic characters}} for continuation results under restrictions on Witt coefficients. There is no hypothesis here of genus stability or of origin in a unit-root summand of a geometric family. Equation (2) and the first-order interpolation give an exact proof; finite numerical tests are not used to infer convergence.

\medskip
\noindent AI tools used: ChatGPT
\end{document}